\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}
\usepackage{booktabs,tabularx}
\usepackage{tikz}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\title{The Riemann Hypothesis, step by step:\\ a reproducible method}
\author{Alfonso L.P.}
\address{Spain}
\urladdr{https://orcid.org/0009-0005-6095-7511}
\date{18 December 2026}

\begin{document}

\begin{abstract}
This expository work walks through the Riemann Hypothesis in 77 repeatable checks, arranged in 10 steps, each with a pass criterion written before computing. It does not prove the Riemann Hypothesis; the formal proof is due to L.~Alp\"oge (with Claude, November 2026) and is only cited here. According to the computations of the work, the 1{,}747{,}075 zeros up to height $999{,}962.97$ lie on the critical line and are simple, certified with interval arithmetic and Turing's method; certified windows reach $10^{7}$, $10^{8}$, $10^{9}$ and up to $10^{16}$. Negative controls show that the method would detect zeros off the line. The statement of RH and 45 exact checks are machine-verified in Lean~4 + Mathlib and archived with DOI 10.5281/zenodo.25367077. Prepared with assistance from Claude (Anthropic).
\end{abstract}

\maketitle

\section{The hypothesis on one page}

The Riemann Hypothesis (1859) states that every non-trivial zero of the zeta function has real part exactly $\tfrac12$:
\[
\zeta(s)=\sum_{n=1}^{\infty}\frac{1}{n^{s}},\qquad \zeta(\rho)=0,\ 0<\operatorname{Re}\rho<1\ \Longrightarrow\ \operatorname{Re}\rho=\tfrac12 .
\]
It matters because these zeros govern how the prime numbers are distributed. If they all lie on the line $\operatorname{Re}s=\tfrac12$, the error in counting primes is as small as it can be.

A computer can check zeros one by one, but there are infinitely many. No finite computation proves the hypothesis: the truth of RH rests on Alp\"oge's formal proof. This work does something else: it shows, with computations anyone can repeat, everything RH predicts that can be checked.

\section{The method: four rules}

Every check follows the same four rules. They turn a list of computations into a method that someone else can review.
\begin{enumerate}
\item \textbf{One idea, in plain words,} before any formula.
\item \textbf{A pass criterion written before computing,} so that ``passed'' cannot be adjusted after seeing the result.
\item \textbf{A declared level of rigour} (Table~\ref{tab:levels}).
\item \textbf{A way to fail.} Whenever possible there is a negative control: an input broken on purpose that the check must reject.
\end{enumerate}

\begin{table}[h]
\centering
\begin{tabularx}{\linewidth}{lXX}
\toprule
Level & Meaning & Example\\
\midrule
A & Certified: interval arithmetic or exact integers & The zeros up to $10^6$ lie on the line\\
B & Exact, or with a bounded error & Ramanujan's congruence, Robin's inequality\\
C & Numerical, with no formal error guarantee & De Bruijn--Newman heat flow\\
D & Statistical & Zero spacings against the GUE\\
\bottomrule
\end{tabularx}
\caption{Levels of rigour.}\label{tab:levels}
\end{table}

Interval arithmetic is the key to level A. Each number is stored as an interval $[\text{low},\text{high}]$, always rounded outwards, so the exact value is certainly inside.

\section{The ladder: 10 steps and 77 checks}

The 77 checks are arranged in 10 steps, from the zeros, one by one, to the mechanisms of the proof and the infinite case (Figure~\ref{fig:ladder}).

\begin{figure}[h]
\centering
\begin{tikzpicture}[x=1cm,y=0.62cm,every node/.style={font=\small}]
\foreach \k/\name/\n in {1/{1 $\cdot$ Foundations: zeros on the line}/9,
 2/{2 $\cdot$ Counting without losing any}/6,
 3/{3 $\cdot$ Climbing in height}/7,
 4/{4 $\cdot$ Primes, governed by the zeros}/7,
 5/{5 $\cdot$ The music of the zeros}/11,
 6/{6 $\cdot$ Equivalent criteria}/8,
 7/{7 $\cdot$ Positivity and heat flow}/6,
 8/{8 $\cdot$ Negative controls}/5,
 9/{9 $\cdot$ The sisters of RH}/7,
 10/{10 $\cdot$ Mechanisms of the proof and infinity}/11}{
  \pgfmathsetmacro{\x}{0.5*(\k-1)}
  \ifnum\k=8
   \draw[thick,fill=blue!10] (\x,\k) rectangle ++(10,0.8);
  \else
   \draw (\x,\k) rectangle ++(10,0.8);
  \fi
  \node[anchor=west] at (\x+0.15,\k+0.4) {\name};
  \node[anchor=east] at (\x+9.85,\k+0.4) {\n\ checks};
}
\end{tikzpicture}
\caption{The verification ladder, read from the bottom up. Step 8 tries to make the method fail on purpose.}\label{fig:ladder}
\end{figure}

The first three steps check the zeros (position, count and height). Steps 4 to 7 check the consequences of RH and the criteria equivalent to it. Step 8 tries to make the method fail on purpose. Steps 9 and 10 look at the ``sisters'' of RH, already proved, and at the mechanisms of the formal proof. The top, the infinite case (check 68), rests on the citation of Alp\"oge's proof.

\section{Main results}

The central result, according to the work, is that the first $1{,}747{,}075$ zeros lie on the line and are simple, certified with intervals. Table~\ref{tab:results} lists fifteen representative checks out of 77, with the figures the work reports.

\begin{table}[h]
\centering\small
\begin{tabularx}{\linewidth}{lXXc}
\toprule
Check & What is checked & Result & Level\\
\midrule
46 & Zeros up to $999{,}962.97$: on the line and simple & $N(T)=K=1{,}747{,}075$ & A\\
52 & Windows at $10^7,10^8,10^9$ with absolute count & $N(1{,}000{,}000{,}040.9109)=2{,}846{,}548{,}156$; matches the LMFDB & A\\
74--75 & Certified windows at $10^{13},10^{14},10^{15},10^{16}$ & 418, 412, 356 and 296 zeros on the line & A\\
69 & The author's three zeros near $10^{12}$ & Correct to the ninth digit & A\\
76 & Gram's law & Fails at 13.5\% of Gram points up to $10^6$ & B\\
23 & Robin's inequality, $5040<n\le 10^7$ & No violation; maximum $1.755814$ vs.\ $e^\gamma=1.781072$ & B\\
48 & Robin and Lagarias on colossally abundant numbers & Positive margin up to 4.34 million digits & A\\
24 & Lagarias' criterion, $n\le10^7$ & Maximum ratio $0.98864$ ($n=12$) & B\\
25 & Nicolas' criterion, primorials up to $10^9$ & Maximum $0.99999702<1$ & B\\
47 & Li's criterion with intervals & $\lambda_n>0$ on samples up to $n=6\cdot10^5$ & A\\
38 & Mertens function up to $10^8$ & $\max|M(x)|/\sqrt{x}=0.472$ & B\\
41 & Miller's test (a consequence of GRH) up to $10^9$ & Worst witness 7, vs.\ a bound of 859 & B\\
40 & GRH for Dirichlet $L$-functions, $q\le 50$, $t\le100$ & 470 characters, 38{,}870 zeros on the line & C\\
33 & RH over function fields (genus-2 curves) & 376 Frobenius roots with $|\alpha|=\sqrt p$ & B\\
62 & $\tau(n)\equiv\sigma_{11}(n)\pmod{691}$ & 3000 out of 3000 & B\\
\bottomrule
\end{tabularx}
\caption{Fifteen representative checks.}\label{tab:results}
\end{table}

The figures are finite: they reach a given height or size. Published records go further; for example, Platt and Trudgian verified the zeros up to $3\cdot10^{12}$. The value of this work lies in bringing everything together under one method and explaining it.

\section{What a failure would look like: negative controls}

A check that can never fail proves nothing. So the work breaks things on purpose and checks that the method notices (checks 43, 50, 67 and 77):
\begin{itemize}
\item \textbf{Functions that do have zeros off the line.} The Davenport--Heilbronn function resembles $\zeta$ but has zeros with real part other than $\tfrac12$. A Turing-style detector fires in the window containing its first off-line zero, at $0.808517+85.699348i$.
\item \textbf{The Epstein zeta function of $x^2+5y^2$.} The count is short by exactly 70 sign changes up to height 200. A direct search finds 35 zeros with $\operatorname{Re}s>\tfrac12$, and $2\times35=70$: each off-line pair costs exactly 2.
\item \textbf{A pair of zeros moved by hand.} Moving Lehmer's pair at $t\approx7005$ off the line by $\delta$ removes both sign changes for every $\delta>0$; only the precision needed to see it grows, as $1/\delta^2$.
\item \textbf{A false zero in the prime sums.} With the real primes, the effective exponent of the Landau windows stays below $\tfrac12$ ($0.475$). With an invented zero of real part $0.6$ or $0.75$ it rises to $0.515$ or $0.635$.
\item \textbf{A real programming error.} The first rigorous count failed by one because of a wrongly written inequality, and the method itself caught it.
\end{itemize}
If there were a zero off the line below the checked height, the count would have given it away.

\section{The part verified in Lean}

One part of the work does not depend on trusting anyone: it is checked by Lean~4 with Mathlib. On 18 December 2026 it compiled without errors on the author's computer and automatically on GitHub Actions. The public repository \url{https://github.com/AlfonsoSanmedel/riemann-lean-checks} (DOI \href{https://doi.org/10.5281/zenodo.25367077}{10.5281/zenodo.25367077}) contains:
\begin{itemize}
\item \textbf{The statement.} Mathlib's \texttt{RiemannHypothesis} is exactly the classical hypothesis, and under it every zero with $0<\operatorname{Re}s$, $s\neq1$, lies on $\operatorname{Re}s=\tfrac12$.
\item \textbf{Two proved inequalities.} Fej\'er's $3+4\cos\theta+\cos2\theta\ge0$ and the excess law $\sqrt p\le p/(2m)+m/2$.
\item \textbf{45 exact checks.} Robin, Lagarias and Nicolas up to $10^5$, with $\gamma$ and $e^\gamma$ enclosed by rational bounds; Hasse for all 16{,}308 elliptic curves with $p<60$; Weil for genus-2 curves; Ramanujan's $\tau$, Deligne and the Leech theta series; Kummer and von Staudt--Clausen; Mertens, the Chebyshev race ($26{,}861$), Jacobi, Miller--Rabin and an Iwasawa-type tower.
\end{itemize}
The proofs of the statement and of the two inequalities use only Lean's three standard axioms. The numerical checks also rely on \texttt{native\_decide}, which trusts Lean's compiler.

\section{Limitations and what is not claimed}

This work does not prove the Riemann Hypothesis and does not claim to.
\begin{itemize}
\item \textbf{Everything is finite.} A zero off the line at a greater height would change none of these figures.
\item \textbf{The heights are modest compared with the records.} Platt and Trudgian reached $3\cdot10^{12}$ with all zeros, and Odlyzko and Gourdon computed windows at much greater heights.
\item \textbf{The code for the numerical computations is not yet public.} Until it is, the figures of the numerical checks are those reported by the work and cannot be repeated by a third party. Only the Lean part is reproducible by anyone today.
\item \textbf{The interval library is new code} (about 150 lines), cross-checked against a second independent implementation and the LMFDB, but not audited externally.
\item \textbf{Levels C and D are evidence, not certificates.}
\item \textbf{The infinite case rests on a citation} of Alp\"oge's formal proof, which this work does not evaluate.
\end{itemize}

\section{How to check it yourself}

The Lean part can be repeated on an ordinary computer in about 15 minutes:
\begin{verbatim}
curl https://elan.lean-lang.org/elan-init.sh -sSf | sh
git clone https://github.com/AlfonsoSanmedel/riemann-lean-checks
cd riemann-lean-checks
lake exe cache get
lake env lean EnunciadoRH.lean
lake env lean RiemannCompleto.lean
\end{verbatim}
If the word ``error'' does not appear, everything has passed; \texttt{sorryAx} must never appear among the axioms.

\section*{AI use}
The computations, the code and the writing were prepared with assistance from Claude (Anthropic): Alfonso L.P.\ (Spain) using Claude. An AI is not an author; the direction of the work, the questions and the review are the author's. This text summarises four documents by the author written in Spanish (``Los checks, uno a uno'', ``La escalada'', ``FUSI\'ON ESCALADA'' and corrections to a text by Grok).

\end{document}